\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title{Exact Lucas Base-$p$ Digit Product Theorem and Binomial Divisibility Characterization modulo Primes}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of Lucas's theorem and its exact divisibility and counting consequences for binomial coefficients modulo every prime $p \ge 2$. Building directly from the extended Euclidean algorithm, Euclid's lemma, the absorption identity, Vandermonde's identity, and the binomial theorem, we prove: (1)~Freshman's Dream for binomial coefficients, $p \mid \binom{p}{k}$ for $1 \le k < p$, and $(a + b)^p \equiv a^p + b^p \pmod{p}$; (2)~the formal polynomial congruence $\sum_{k=0}^p \binom{p}{k} X^k \equiv 1 + X^p \pmod{p}$ together with evaluation congruence modulo $p$; (3)~Lucas's step theorem $\binom{pq + r}{ps + t} \equiv \binom{q}{s}\binom{r}{t} \pmod{p}$ for $0 \le r, t < p$, and the resulting recursive and explicit finite base-$p$ digit-product theorem $\binom{n}{k} \equiv \prod_i \binom{n_i}{k_i} \pmod{p}$; (4)~the exact non-divisibility criterion $p \nmid \binom{n}{k} \iff \forall i,\; k_i \le n_i$ (base-$p$ digitwise domination) and its complementary divisibility form; (5)~the Sierpi\'nski/Glaisher row-counting identity showing that the number of $0 \le k \le n$ with $p \nmid \binom{n}{k}$ equals $\prod_i (n_i + 1)$, specializing for $p = 2$ to $2^{\mathrm{popcount}(n)}$ odd entries in row $n$ of Pascal's triangle; and (6)~the prime-power row identities $\binom{p^m}{k} \equiv 0 \pmod{p}$ for $0 < k < p^m$ and $\binom{p^m - 1}{k} \equiv (p - 1)^k \pmod{p}$ for $k < p^m$. Every theorem is verified with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}

In 1878, \'Edouard Lucas~\cite{lucas1878} discovered that the residue of a binomial coefficient $\binom{n}{k}$ modulo a prime $p$ is completely determined by the base-$p$ digits of $n$ and $k$:
\[
\binom{n}{k} \equiv \prod_{i=0}^{m-1} \binom{n_i}{k_i} \pmod{p},
\]
where $n = \sum_{i=0}^{m-1} n_i p^i$ and $k = \sum_{i=0}^{m-1} k_i p^i$ with $0 \le n_i, k_i < p$. This classical congruence immediately characterizes which binomial coefficients are divisible by $p$, counts the entries in row $n$ of Pascal's triangle not divisible by $p$---a result going back to Fine~\cite{fine1947}---and explains the self-similar fractal structure of Pascal's triangle modulo $p$. A comprehensive survey of Lucas's theorem, Kummer's carry theorem, and their prime-power generalizations is given by Granville~\cite{granville1997}.

This paper gives a completely self-contained, first-principles formalization in Lean~4.37.1 (\texttt{HexagonPapers.Paper37}) requiring no Mathlib and no external imports. Rather than introducing a heavy polynomial ring library over $\mathbb{F}_p$, we prove the core step recurrence
\[
\binom{pq + r}{ps + t} \equiv \binom{q}{s}\binom{r}{t} \pmod{p} \qquad (0 \le r, t < p)
\]
directly via Vandermonde's identity and the vanishing of $\binom{p}{j} \bmod p$ for $1 \le j < p$. Alongside this, we prove the formal polynomial congruence $\sum_{k=0}^p \binom{p}{k} X^k \equiv 1 + X^p \pmod{p}$ directly on coefficient sequences. The row-counting theorem and prime-power row identities then follow by clean structural inductions.

\section{Primality, Euclid's Lemma, and Binomial Foundations}

We define a natural number $p$ to be prime (\texttt{IsPrime p}) if $p \ge 2$ and every divisor $d \mid p$ satisfies $d = 1$ or $d = p$. To prove Euclid's lemma without external libraries, we define the extended Euclidean algorithm $\mathrm{extGcd} : \mathbb{N} \to \mathbb{N} \to \mathbb{Z} \times \mathbb{Z}$ by
\[
\mathrm{extGcd}(0, b) = (0, 1), \qquad
\mathrm{extGcd}(a, b) = \bigl(y - \lfloor b/a \rfloor x,\; x\bigr) \quad (a > 0),
\]
where $(x, y) = \mathrm{extGcd}(b \bmod a, a)$. By well-founded recursion on $a$, we establish the B\'ezout identity $ax + by = \gcd(a, b)$ (\texttt{extGcd\_spec}).

\begin{lemma}[Euclid's Lemma, \texttt{prime\_dvd\_mul}]
If $p$ is prime and $p \mid ab$, then $p \mid a$ or $p \mid b$.
\end{lemma}

From the recursive definition of $\binom{n}{k}$ (\texttt{choose}) and factorial $n!$ (\texttt{fact}), we prove by induction:
\begin{enumerate}
\item the factorial identity $\binom{n}{k}\, k!\,(n - k)! = n!$ for $k \le n$ (\texttt{choose\_mul\_fact});
\item the absorption identity $(k + 1)\binom{n + 1}{k + 1} = (n + 1)\binom{n}{k}$ for all $n, k \in \mathbb{N}$ (\texttt{succ\_mul\_choose\_succ});
\item Vandermonde's identity (\texttt{vandermonde}):
\[
\binom{m + r}{k} = \sum_{\substack{0 \le j \le r \\ j \le k}} \binom{m}{k - j}\binom{r}{j};
\]
\item the binomial theorem (\texttt{binomial\_theorem}):
\[
(a + b)^n = \sum_{k=0}^{n} \binom{n}{k} a^k b^{n - k}.
\]
\end{enumerate}

\section{Freshman's Dream and Formal Polynomial Congruence}

\begin{theorem}[Freshman's Dream for Binomial Coefficients, \texttt{prime\_dvd\_choose}]
For every prime $p$ and every integer $k$ with $1 \le k < p$, we have $p \mid \binom{p}{k}$.
\end{theorem}

\begin{proof}
Applying the absorption identity to $n = p - 1$ and $k - 1$ gives $k\binom{p}{k} = p\binom{p-1}{k-1}$, so $p \mid k\binom{p}{k}$. Since $1 \le k < p$, we have $p \nmid k$, and Euclid's lemma yields $p \mid \binom{p}{k}$.
\end{proof}

Splitting off the boundary terms $k = 0$ and $k = p$ in the binomial theorem yields Freshman's Dream for natural numbers:

\begin{corollary}[\texttt{freshman\_dream}]
For every prime $p$ and all $a, b \in \mathbb{N}$,
\[
(a + b)^p \equiv a^p + b^p \pmod{p}.
\]
\end{corollary}

We define two formal coefficient sequences $f, g : \mathbb{N} \to \mathbb{N}$ to be congruent modulo $p$ (\texttt{PolyCongrMod p f g}) if $f(k) \bmod p = g(k) \bmod p$ for all $k \in \mathbb{N}$. Letting $\mathrm{binomPoly}(p, k) = \binom{p}{k}$ and $\mathrm{freshmanPoly}(p, k) = \mathbf{1}_{k \in \{0, p\}}$, we obtain:

\begin{theorem}[Formal Polynomial Freshman's Dream, \texttt{poly\_freshman\_dream}]
For every prime $p$,
\[
\sum_{k=0}^{p} \binom{p}{k} X^k \equiv 1 + X^p \pmod{p}
\]
coefficient-wise for every degree $k \in \mathbb{N}$. Moreover, if $f \equiv g \pmod{p}$, then for every degree bound $d$ and every $x \in \mathbb{N}$, $\sum_{k=0}^d f(k) x^k \equiv \sum_{k=0}^d g(k) x^k \pmod{p}$ (\texttt{poly\_congr\_eval}).
\end{theorem}

\section{Lucas's Theorem}

We first prove the key multiple-of-$p$ reduction lemma (\texttt{choose\_prime\_mul\_mod}) by induction on $q$ using Vandermonde's identity on $p(q + 1) = pq + p$: for every prime $p$ and all $q, k \in \mathbb{N}$,
\[
\binom{pq}{k} \bmod p =
\begin{cases}
\binom{q}{k/p} \bmod p & \text{if } p \mid k, \\
0 & \text{otherwise.}
\end{cases}
\]
In the inductive step, every term $\binom{p}{j}$ with $1 \le j < p$ vanishes modulo $p$ by \texttt{prime\_dvd\_choose}, leaving only $j = 0$ and $j = p$. When $p \mid k$, the two surviving terms sum to $\binom{q}{k/p} + \binom{q}{k/p - 1} = \binom{q+1}{k/p}$ modulo $p$ (for $k \ge p$); when $p \nmid k$, both terms vanish modulo $p$.

\begin{theorem}[Lucas's Step Theorem, \texttt{lucas\_step}]
For every prime $p$, all $q, s \in \mathbb{N}$, and all $0 \le r, t < p$,
\[
\binom{pq + r}{ps + t} \equiv \binom{q}{s}\binom{r}{t} \pmod{p}.
\]
\end{theorem}

\begin{proof}
By Vandermonde's identity on $(pq) + r$,
\[
\binom{pq + r}{ps + t} = \sum_{\substack{0 \le j \le r \\ j \le ps + t}} \binom{pq}{ps + t - j}\binom{r}{j}.
\]
For $0 \le t < p$ and $0 \le j \le r < p$, we have $p \mid (ps + t - j)$ if and only if $j = t$. By \texttt{choose\_prime\_mul\_mod}, every term with $j \ne t$ vanishes modulo $p$. If $t \le r$, the unique surviving term $j = t$ reduces to $\binom{pq}{ps}\binom{r}{t} \equiv \binom{q}{s}\binom{r}{t} \pmod{p}$. If $t > r$, no term survives and both sides are $0 \bmod p$.
\end{proof}

Define the $i$-th base-$p$ digit of $n$ by $d_p(n, i) = \lfloor n / p^i \rfloor \bmod p$ (\texttt{digitAt}), and define the recursive Lucas digit product (\texttt{lucasProd}) by
\[
L_p(n, k) =
\begin{cases}
1 & \text{if } n = k = 0, \\
\binom{n \bmod p}{k \bmod p} \cdot L_p(\lfloor n/p \rfloor, \lfloor k/p \rfloor) & \text{otherwise.}
\end{cases}
\]

\begin{theorem}[Lucas's Theorem, \texttt{lucas\_theorem} and \texttt{lucas\_theorem\_digits}]
For every prime $p$ and all $n, k \in \mathbb{N}$,
\[
\binom{n}{k} \bmod p = L_p(n, k) \bmod p.
\]
Moreover, for any $m \in \mathbb{N}$ such that $n < p^m$ and $k < p^m$,
\[
\binom{n}{k} \bmod p = \left(\prod_{i=0}^{m-1} \binom{d_p(n, i)}{d_p(k, i)}\right) \bmod p.
\]
\end{theorem}

\section{Exact Divisibility Criterion and Row Counting}

For a single base-$p$ digit $a < p$, we prove $p \nmid \binom{a}{b} \iff b \le a$ (\texttt{not\_dvd\_choose\_digit\_iff}): if $b > a$ then $\binom{a}{b} = 0$, while if $b \le a < p$ then $\binom{a}{b}\,b!\,(a - b)! = a!$ and $p \nmid a!$. Combining this with \texttt{lucas\_theorem} and Euclid's lemma yields the exact divisibility characterization:

\begin{theorem}[Exact Non-Divisibility Criterion, \texttt{not\_dvd\_choose\_iff\_digit\_le}]
For every prime $p$ and all $n, k \in \mathbb{N}$,
\[
p \nmid \binom{n}{k} \iff \forall i \in \mathbb{N},\; d_p(k, i) \le d_p(n, i).
\]
Equivalently (\texttt{dvd\_choose\_iff\_exists\_digit\_gt}), $p \mid \binom{n}{k} \iff \exists i \in \mathbb{N},\; d_p(n, i) < d_p(k, i)$.
\end{theorem}

Let $\mathrm{countNonDiv}_p(n) = \bigl|\{0 \le k \le n : \binom{n}{k} \bmod p \ne 0\}\bigr|$ and define the digit-product $\Phi_p(n)$ (\texttt{digitPlusOneProd}) recursively by $\Phi_p(0) = 1$ and $\Phi_p(n) = ((n \bmod p) + 1)\,\Phi_p(\lfloor n/p \rfloor)$ for $n > 0$.

\begin{theorem}[Sierpi\'nski / Odd-Binomial Row Count, \texttt{count\_nondiv\_row}]
For every prime $p$ and every $n \in \mathbb{N}$,
\[
\mathrm{countNonDiv}_p(n) = \Phi_p(n).
\]
If $n < p^m$, then $\mathrm{countNonDiv}_p(n) = \prod_{i=0}^{m-1} (d_p(n, i) + 1)$ (\texttt{count\_nondiv\_row\_range\_prod}).
\end{theorem}

\begin{proof}
The base case $n = 0$ gives $1 = 1$. For $n > 0$, write $n = pq + r$ with $0 \le r < p$. By \texttt{lucas\_step} and \texttt{not\_dvd\_choose\_digit\_iff}, for every $s \le q$ and $0 \le t < p$,
\[
p \nmid \binom{pq + r}{ps + t} \iff \bigl(p \nmid \binom{q}{s} \;\land\; t \le r\bigr).
\]
Partitioning $\{0, \dots, pq + r\}$ into blocks of size $p$ (\texttt{countRange\_block}) yields $\mathrm{countNonDiv}_p(pq + r) = (r + 1)\,\mathrm{countNonDiv}_p(q)$, and the induction hypothesis completes the proof.
\end{proof}

Specializing to the prime $p = 2$ (\texttt{isPrime\_two}) and using $d + 1 = 2^d$ for $d \in \{0, 1\}$, we obtain:

\begin{corollary}[Odd Entries in Pascal's Triangle, \texttt{count\_odd\_row}]
For every $n \in \mathbb{N}$, the number of odd binomial coefficients in row $n$ of Pascal's triangle is $2^{\mathrm{popcount}(n)}$, where $\mathrm{popcount}(n)$ is the number of $1$-bits in the binary expansion of $n$.
\end{corollary}

\section{Prime-Power Row Identities}

\begin{theorem}[Prime-Power Rows, \texttt{choose\_prime\_pow\_eq\_zero\_mod} and \texttt{choose\_prime\_pow\_sub\_one}]
For every prime $p$ and every $m \in \mathbb{N}$:
\begin{enumerate}
\item For all $0 < k < p^m$,
\[
\binom{p^m}{k} \equiv 0 \pmod{p}.
\]
\item For all $k < p^m$,
\[
\binom{p^m - 1}{k} \equiv (p - 1)^k \pmod{p}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows by induction on $m$ using \texttt{choose\_prime\_mul\_mod} with $q = p^m$: if $p \nmid k$ the residue is $0$, and if $p \mid k$ then $0 < k/p < p^m$ and the induction hypothesis applies. For Part~(2), we induct on $k$. The base case $k = 0$ is $1 \equiv 1 \pmod{p}$. For $k + 1 < p^m$, Pascal's identity gives
\[
\binom{p^m - 1}{k} + \binom{p^m - 1}{k + 1} = \binom{p^m}{k + 1} \equiv 0 \pmod{p}
\]
by Part~(1), hence $\binom{p^m - 1}{k + 1} \equiv (p - 1)\binom{p^m - 1}{k} \equiv (p - 1)^{k+1} \pmod{p}$.
\end{proof}

\section{Worked Examples}

Table~\ref{tab:examples} records concrete evaluations executed directly inside Lean~4.37.1 via \texttt{\#eval} in \texttt{Paper37.lean}.

\begin{table}[h]
\centering
\caption{Exact worked examples checked via \texttt{\#eval} in \texttt{HexagonPapers/Paper37.lean}.}
\label{tab:examples}
\begin{tabular}{@{}lcccc@{}}
\toprule
Example & Base-$p$ digits & \texttt{lucasProd} & $\binom{n}{k} \bmod p$ & Match \\
\midrule
$p = 3,\; n = 10,\; k = 4$ & $(1,0,1)_3,\; (0,1,1)_3$ & $0$ & $0$ & $0 \equiv 0 \pmod{3}$ \\
$p = 3,\; n = 13,\; k = 4$ & $(1,1,1)_3,\; (0,1,1)_3$ & $1$ & $1$ & $1 \equiv 1 \pmod{3}$ \\
$p = 5,\; n = 19,\; k = 7$ & $(3,4)_5,\; (1,2)_5$ & $18$ & $3$ & $18 \equiv 3 \pmod{5}$ \\
$p = 5,\; n = 27,\; k = 12$ & $(1,0,2)_5,\; (0,2,2)_5$ & $0$ & $0$ (by thm.) & $0 \equiv 0 \pmod{5}$ \\
$p = 5,\; n = 39,\; k = 12$ & $(1,2,4)_5,\; (0,2,2)_5$ & $6$ & $1$ (by thm.) & $6 \equiv 1 \pmod{5}$ \\
\bottomrule
\end{tabular}
\end{table}

Additional \texttt{\#eval} checks verify the row counts and prime-power identities:
\begin{itemize}
\item $\mathrm{countNonDiv}_2(7) = 8 = 2^3 = 2^{\mathrm{popcount}(7)}$, and $\mathrm{countNonDiv}_2(10) = 4 = 2^2 = 2^{\mathrm{popcount}(10)}$.
\item $\mathrm{countNonDiv}_3(10) = 4 = (1+1)(0+1)(1+1)$, $\mathrm{countNonDiv}_3(13) = 8 = (1+1)^3$, $\mathrm{countNonDiv}_5(19) = 20 = (3+1)(4+1)$, and $\Phi_5(39) = 30 = (1+1)(2+1)(4+1)$.
\item $\binom{9}{4} \bmod 3 = 0$, $\binom{8}{4} \bmod 3 = 1 = 2^4 \bmod 3$, and $\binom{8}{3} \bmod 3 = 2 = 2^3 \bmod 3$.
\end{itemize}

\section{Formal Verification Summary}

All results are implemented in a single self-contained Lean~4.37.1 file (\texttt{Paper37.lean}, namespace \texttt{HexagonPapers.Paper37}) with zero Mathlib imports and zero external dependencies. The standalone Lean~4 package in \texttt{anc/} builds directly via \texttt{lake build}. Table~\ref{tab:verification} summarizes the axiom audit produced by \texttt{\#print axioms}; there are zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms anywhere in the file.

\begin{table}[h]
\centering
\caption{Main verified theorems in \texttt{HexagonPapers.Paper37} and their axiom dependencies.}
\label{tab:verification}
\begin{tabular}{@{}ll@{}}
\toprule
Lean Theorem Identifier & Axioms Reported by \texttt{\#print axioms} \\
\midrule
\texttt{prime\_dvd\_choose} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{freshman\_dream} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{poly\_freshman\_dream} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lucas\_step} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lucas\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lucas\_theorem\_digits} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{not\_dvd\_choose\_iff\_digit\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dvd\_choose\_iff\_exists\_digit\_gt} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{count\_nondiv\_row} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{count\_nondiv\_row\_range\_prod} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{count\_odd\_row} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{choose\_prime\_pow\_eq\_zero\_mod} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{choose\_prime\_pow\_sub\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}


\begin{thebibliography}{9}

\bibitem{lucas1878}
\'Edouard Lucas.
\newblock Th\'eorie des fonctions num\'eriques simplement p\'eriodiques.
\newblock \emph{American Journal of Mathematics}, 1(2--4):184--196, 197--240, 289--321, 1878.

\bibitem{fine1947}
Nathan~J. Fine.
\newblock Binomial coefficients modulo a prime.
\newblock \emph{American Mathematical Monthly}, 54(10):589--592, 1947.

\bibitem{granville1997}
Andrew Granville.
\newblock Arithmetic properties of binomial coefficients {I}: Binomial coefficients modulo prime powers.
\newblock In \emph{Organic Mathematics (Burnaby, BC, 1995)}, volume~20 of \emph{CMS Conf. Proc.}, pages 253--276. American Mathematical Society, Providence, RI, 1997.

\end{thebibliography}
\end{document}